\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[textwidth=6.16in,textheight=8.94in,top=1.06in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=.91]{inconsolata}
\usepackage{microtype,booktabs,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{16344C}
\definecolor{accent}{HTML}{006763}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Binary Digit Changes of the Lemniscate Period},
 pdfauthor={Mick Darling},pdfsubject={Diophantine approximation and digit changes}]{hyperref}
\pdftrailerid{}
\titleformat{\section}{\Large\bfseries\color{ink}}{\color{accent}\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{7pt}
\titlespacing*{\subsection}{0pt}{9pt plus 2pt}{4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon_*}
\newcommand{\CO}{C_\Omega}
\newcommand{\lean}[1]{\textnormal{\texttt{\detokenize{#1}}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{23}{26}\selectfont\bfseries\color{ink} Binary Digit Changes of the\\Lemniscate Period\par}
\vspace{9pt}
{\large Mick Darling}\quad\textperiodcentered\quad Dollhouse Research\\[3pt]
{\small\href{https://orcid.org/0009-0008-7116-1393}{ORCID 0009-0008-7116-1393}\quad\textperiodcentered\quad 20 December 2026}
\end{center}
\noindent{\color{accent}\rule{\linewidth}{.7pt}}
\begin{list}{}{\leftmargin=1.25em\rightmargin=1.25em\topsep=5pt}
\item\small
\textbf{\color{ink}Abstract.}
We give an explicit lower bound of order $(\log N)^{5/4}/(\log\log N)^{3/4}$ for
the number of adjacent changes among the first $N$ binary digits of the
fractional part of the lemniscate period. A block with few changes gives a
good dyadic approximation. We show that only a bounded number of blocks
at each fixed parameter can do so, by excluding tuples whose successive
logarithmic weights grow by a prescribed factor. The proof separates
the cost of differentiating an elliptic auxiliary polynomial from the
weight used to impose its vanishing. The resulting counting threshold
is explicit even though the threshold for interpolation depends on the
tuple. The results are formalized in Lean~4.
\end{list}

\section{The binary expansion}
We use the normalization
\[
 \Omega=2\int_0^1\frac{du}{\sqrt{1-u^4}}.
\]
For $x\in\R$ put $F_i(x)=\lfloor 2^i x\rfloor$ and $d_i(x)=F_i(x)\bmod 2$
for $i\in\N=\{0,1,\ldots\}$. The fractional digits begin at $i=1$.
This convention gives trailing zeros at dyadics. Define
\[
 C_x(N)=\#\{1\le i<N:d_i(x)\ne d_{i+1}(x)\}.
\]
Thus $C_x(0)=C_x(1)=0$ and the edge from $N$ to $N+1$ never counts.
Unsubscripted logarithms are natural.

\begin{theorem}\label{main}
For every $N\in\N$ satisfying $2^{72}\le \lean{Nat.log 2 N}$,
\begin{equation}\label{rate}
 \boxed{\displaystyle \CO(N)\ \ge\ 2^{-17}
       \frac{(\log N)^{5/4}}{(\log\log N)^{3/4}}.}
\end{equation}
\end{theorem}
For $N>0$ the integer logarithm here is $\lfloor\log_2 N\rfloor$.
The threshold is $N\ge 2^{2^{72}}$, far beyond direct digit computation.

\begin{corollary}\label{limit}
Inequality~\eqref{rate} holds for all sufficiently large natural $N$, and
$\displaystyle\lim_{N\to\infty}\CO(N)/\log N=+\infty$.
\end{corollary}
The theorem concerns base two. We claim neither optimality of the exponent
nor an asymptotic formula. In particular, we draw no conclusion about
normality or the limiting frequency of either digit.

\clearpage
\section{From denominators to digits}
\subsection{Context}
Two questions about a digit string lead to different counting functions.
Adamczewski and Bugeaud~\cite{ab} study how many distinct factors of a
given length occur in expansions of algebraic irrationals. For changes
between consecutive digits see Bugeaud~\cite[\S8.4]{bugeaud} and Bugeaud
and Evertse~\cite{be}. The count in \cite[\S8.4]{bugeaud} through left
index $n$ corresponds to $C_x(n+1)$ in base two. Questions about random
behaviour of the digits of constants, as in Bailey and Crandall~\cite{bc},
ask for much more information than a lower bound on changes.

Mahler's explicit approximation estimates for $\pi$~\cite{mahler} illustrate
the unrestricted denominator problem. For $\Omega$, G.~V.~Chudnovsky
proved that the ordinary irrationality exponent is two~\cite{cubic}.
G.~V. and D.~V.~Chudnovsky~\cite{cm} treat real CM elliptic periods under
their rational curve and differential hypotheses, and powers of $\Omega$.
For digit changes the relevant errors are already of size $q^{-1-\varepsilon}$
for small $\varepsilon>0$. The restriction to powers of two is essential
to the argument below.

Yu~\cite[Theorem 1.1 and Corollary 1.4]{yu} obtains fixed-base exponent
one and superlogarithmic change counts for $\pi$. Our earlier
formalizations treat partly smooth denominators for $\Omega$~\cite{ell}
and imaginary-quadratic angles~\cite{angles}. The former supplies the
elliptic determinant estimates used here. Its product condition on
preceding weights can grow faster than any fixed multiple of the last
weight. The exchange argument for $\pi$~\cite{exchange} yields the same
powers $5/4$ and $3/4$ in every integer base. We adapt that argument to
the cubic geometry of $\Omega$. A fixed ratio of successive weights will
cost a fixed spacing of block indices.

\subsection{The approximation input}
For an integer $k\ge8$ set
\begin{equation}\label{schedule}
 T=2^k,\quad \eps=128/T,\quad m=100kT^2,\quad d=32km,\quad D=2^d,\quad \ell=d+3.
\end{equation}
For written denominators $q_i\ge2$ put $w_i=\lceil\log q_i\rceil$,
numbering the $m$ entries from one. The separation conditions are
\begin{equation}\label{sep}
 D<w_1,\qquad Dw_i<w_{i+1}\quad(1\le i<m).
\end{equation}
\begin{theorem}[Dyadic tuple exclusion]\label{exclude}
For each $k\ge8$ there are no $p_i\in\Z$, $n_i\in\N$, $n_i\ge1$
$(1\le i\le m)$ satisfying \eqref{sep} with $q_i=2^{n_i}$ and
\[
 \left|\Omega-\frac{p_i}{q_i}\right|\le q_i^{-(1+\eps)}
 \qquad(1\le i\le m).
\]
\end{theorem}
There is no coprimality or distinct-value hypothesis. Cancelling a power
of two would change the weights. We prove Theorem~\ref{exclude} in
Section~\ref{det} after deriving its consequences.
\begin{corollary}\label{epsilon}
For any real $\varepsilon>0$ take $k=\max(8,\lceil\log_2(128/\varepsilon)\rceil)$.
The same exclusion holds with error $q_i^{-(1+\varepsilon)}$ at this $k$.
\end{corollary}
\begin{proof}
Then $2^k\ge128/\varepsilon$, so $\eps\le\varepsilon$ and each error
bound implies the one in Theorem~\ref{exclude}.
\end{proof}

\clearpage
\section{Counting the exceptional blocks}\label{blocks}
\subsection{Which endpoint of a run?}
\begin{lemma}\label{run}
Let $x\in\R$ and $n,s\in\N$. If $d_i(x)=b\in\{0,1\}$ for every
$n<i\le n+s$, put $p=F_n(x)+b$. Then
\[
 |x-p/2^n|\le 2^{-(n+s)},
 \qquad b=0\ \Longrightarrow\ |x-p/2^n|<2^{-(n+s)}.
\]
\end{lemma}
\begin{proof}
Since $F_{i+1}=2F_i+d_{i+1}$, induction gives $F_{n+s}+b=2^s(F_n+b)$.
After multiplication by $2^{n+s}$ the signed error is the fractional part
of $2^{n+s}x$ minus $b$. It lies in $[0,1)$ for zeros and in $[-1,0)$
for ones.
\end{proof}
At $x=3/8=(.011)_2$, positions 2 and 3 are ones. With $n=1$ and $s=2$,
$p=\lfloor 2x\rfloor+1=1$, and $|3/8-1/2|=1/8$ attains equality.
At $9/16=(.1001)_2$ the same positions are zeros and the error is $1/16$.

\subsection{Internal changes}
Keep \eqref{schedule}. Block $j\ge0$ consists of positions $[2^j,2^{j+1})$.
Write $c_j(x)$ for the number of changes with left position in
$[2^j,2^{j+1}-1)$. Mark $j$ when $c_j(x)<T/256$.
\begin{lemma}\label{approx}
For every real $x$ and marked $j\ge\ell$ there exist $n\in\N$ and $p\in\Z$ with
\[
 2^j\le n+1,\qquad n<2^{j+1},\qquad |x-p/2^n|\le(2^n)^{-(1+\eps)}.
\]
\end{lemma}
\begin{proof}
In a nonempty interval of digits $[a,b)$, the internal change positions
together with $b-1$ are precisely the run ends relative to this interval.
Assign each digit to the first end weakly to its right. If there are
$r$ ends and $rs\le b-a$ with $s\ge1$, one fibre has at least $s$
positions. From its least position $u$ through $u+s-1$ the digits agree,
since any earlier change would have ended the fibre.

Here $r=c_j(x)+1\le T/256=2^{k-8}$ and $j\ge\ell\ge k$. Take
\[
 s=2^{j-(k-8)}=\frac{256\cdot2^j}{T}=\eps\,2^{j+1}.
\]
Then $rs\le2^j$. Set $n=u-1$, allowing $n=2^j-1$ at the left edge.
We have $s\ge\eps n$, so Lemma~\ref{run} gives the claimed error.
\end{proof}

\subsection{Spacing in the sorted set}
\begin{lemma}\label{spacing}
If $S\subset\N$ is finite and $r,h\in\N$ satisfy $rh<|S|$, the entries
at zero-based indices $h,2h,\ldots,rh$ in increasing order belong to $S$,
are at least $h$, and consecutive selections differ by at least $h$.
\end{lemma}
\begin{proof}
For the increasing enumeration $f$, induction gives $f(v)\ge f(u)+v-u$
for $u\le v<|S|$. Apply this first from zero and then to successive indices.
\end{proof}
For $S=\{0,1,3,4,8\}$ and $r=h=2$, one-based ranks $3,5$ give $3,8$.

\clearpage
\section{The finite count and the choice of scale}
\begin{lemma}\label{marks}
For $k\ge8$ and $J\in\N$, at most $m\ell$ indices $0\le j<J$ are
marked for $\Omega$.
\end{lemma}
\begin{proof}
Otherwise apply Lemma~\ref{spacing} to the marked indices with $r=m$ and
$h=\ell$. The one-based ranks $\ell+1,2\ell+1,\ldots,m\ell+1$ yield
$j_1\ge\ell$ and $j_{i+1}\ge j_i+\ell$. Use Lemma~\ref{approx} at each.
For any resulting $j,n$ we have $j\ge2$, hence $n\ge2^j-1\ge3\cdot2^j/4$
and $n\ge1$. Since $2/3<\log 2<1$,
\[
 2^j/2< w=\lceil n\log 2\rceil<3\cdot2^j.
\]
Now $2^\ell=8D$ gives $w_1>4D$ and
$w_{i+1}>2^{j_{i+1}}/2\ge4D\,2^{j_i}>Dw_i$.
This contradicts Theorem~\ref{exclude}.
\end{proof}
\begin{theorem}[Finite count]\label{finite}
For $k\ge8$ and $J,N\in\N$ with $2^J\le N$,
\[
 \CO(N)\ge\frac{T}{256}(J-m\ell)_+,\qquad u_+=\max(u,0).
\]
\end{theorem}
\begin{proof}
The internal edges for $j<J$ are disjoint subsets of the edges counted
by $C_x(N)$, so $\sum_{j<J}c_j(x)\le C_x(N)$. At $x=\Omega$ each unmarked
block contributes at least $T/256$. Apply Lemma~\ref{marks}.
\end{proof}
The loss $m\ell=320000k^3T^4+300kT^2\le320001k^3T^4$ explains the
fourth root in the choice of $T$. We pay for $m$ gaps of length $d+3$
in block indices, although the factor in the weight inequalities is $2^d$.

\begin{lemma}\label{scale}
For $J\ge2^{72}$ put
\[
 L=\lfloor\log_2 J\rfloor,\quad Q=\left\lfloor\frac{J}{2^{20}L^3}\right\rfloor,
 \quad k=\left\lfloor\frac{\lfloor\log_2 Q\rfloor}{4}\right\rfloor.
\]
Then $k\ge8$, $2m\ell<J$ and $J\le 2^{24}L^3T^4$.
\end{lemma}
\begin{proof}
For $L\ge72$, induction from $72$ using $(L+1)^3\le2L^3$ gives
$2^{52}L^3\le2^L$. Thus $Q\ge2^{32}$ and $8\le k\le L$.
Since $T^4\le Q<16T^4$, we get
$2^{20}L^3T^4\le J\le2^{24}L^3T^4$. Use $2\cdot320001<2^{20}$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{main} and Corollary~\ref{limit}]
Take $J=\lfloor\log_2 N\rfloor$ and apply Lemma~\ref{scale}.
Theorem~\ref{finite} gives $JT\le512\CO(N)$. Write $y=\log N$, $z=\log y$.
Then $J\log 2\le y<(J+1)\log 2$ gives $0<y\le J\le2y$.
Since $L\ge72$ and $L\log 2\le\log J\le\log 2+z$, we have $L\le4z$.
Hence
\[
 y^5\le J^5\le2^{24}L^3(JT)^4
 \le2^{30}z^3(512\CO(N))^4\le z^3(2^{17}\CO(N))^4.
\]
Taking fourth roots proves \eqref{rate}. Its hypothesis holds eventually.
For the limit, first fix $k\ge8$ with $T/512$ above any prescribed real
bound. Eventually $J\ge2m\ell$ and $J\ge4$, giving
$\CO(N)/y\ge T/512$ directly.
\end{proof}

\clearpage
\section{Nonvanishing on the elliptic curve}\label{geometry}
We now construct the minors needed for Theorem~\ref{exclude}. The method
belongs to the tradition of zero estimates of Masser and
W\"ustholz~\cite{mw} and Philippon~\cite{phil}, and interpolation
determinants of Laurent~\cite{laurent}. We give the argument for the
change in separation, using the geometric and analytic results of
\cite{cubic,ell} at the points indicated below.

\subsection{The matrix}
Use \eqref{schedule} and put
\[
\begin{aligned}
 t&=1/T,& \eta&=t^2,&\theta&=1-2t+8t^2,& \sigma&=\eta/(16(m+1)),\\
 A&=1-t,& B&=1-t+t^2,& C&=1+t-2t^2,& Z&=(1+\eta)^m,\\
 g&=\lfloor C^{m/2}\rfloor,& K&=g^2,& w_0&=B^{-m},& v_0&=4K\theta^m w_0 .
\end{aligned}
\]
Here $w_0$ is an additional degree weight. On $Y^2=X^3-X$ at $(0,0)$,
write $u=Y$ and let $P(0)=0$, $P^3-P=u^2$. Let $\mathcal L(0)=0$,
$\mathcal L'=1/(3P^2-1)$ be the formal elliptic logarithm. Subscripts on
these series below retain terms of degree strictly less than the subscript.

For $H,S\in\N$ the columns are $X^aY^b\mathbf U^\alpha$ with nonnegative
integer exponents, $b\le1$ and
$w_0(2a+3b)+\sum_iw_i\alpha_i\le H$.
Rows consist of $\lambda\in\{0,\ldots,g-1\}+\mathrm i\{0,\ldots,g-1\}$
and $(s,\beta)\in\N^{m+1}$ with $v_0s+\sum_iw_i\beta_i/\theta<H$.
For $h_i=\lceil w_i/(\theta v_0)\rceil+1$ the entry is
\begin{equation}\label{entry}
 [u^s\mathbf z^\beta]\ P_S(u)^a u^b
  \prod_{i=1}^m\big(\lambda p_i/q_i+\mathcal L_{h_i}(u)+z_i\big)^{\alpha_i}.
\end{equation}
Thus each grid point specifies a packet of Taylor coefficients.
Write $\Delta$ for the determinant using all rows and one selected column
per row, in row order.

\begin{theorem}[Cofinal minors]\label{minor}
Let $k\ge8$, $p_i\in\Z\setminus\{0\}$ and $q_i\in\N$, $q_i\ge2$,
satisfy \eqref{sep}. For every $L\in\N$ there are $H,S\in\N$ with
$H\ge L$, $H>0$, $H\le Sv_0$ and an injective selection with $\Delta\ne0$.
\end{theorem}
We need no approximation hypothesis here. Even $p_i=q_i$ for all $i$
is allowed. Each fixed $i$ separates the grid points since its multiplier
$p_i/q_i$ is nonzero.

\subsection{Volume and weight estimates}
The scalar comparisons in the construction follow by expansion for
$0<t\le1/128$. In particular,
\begin{align*}
 &1/2<\theta<A<B<1,\qquad 1+\eta\le C\le2,\\
 &(1+\eta)A\le B,\quad (1+\eta)B\le C\theta,\quad
 (1+\eta)CB\le1,\quad (1+\eta)C\theta\le1.
\end{align*}
Bernoulli's inequality gives $(1+\eta)^{T^2}\ge2$. Since $m+3\le T^4$,
\[
 Z\ge 2^{100k}=T^{100}>10000(m+1)T^4.
\]
As $m$ is even, rounding the grid side gives $1\le K\le C^m\le4K$.
Consequently $1<w_0\le2^m$, $v_0\ge Z$, $K/w_0\le1/Z$ and $K\theta^m\le1/Z$.

\clearpage
\subsection{Two costs for the elliptic direction}
The original weight vector for jets is $V=(v_0,w_1/\theta,\ldots,w_m/\theta)$.
We have $v_0\le w_0$ and $(1+\sigma)\theta<1$. Since
$K(w_0/v_0)\theta^m=1/4$ and $(1+3\sigma)^{m+1}<4$, the two volume tests are
\[
 (1+3\sigma)^{m+1}K(w_0/v_0)\theta^m<1,\qquad
 (1+3\sigma)^m K\theta^m<1.
\]
The inflation estimate follows by applying Bernoulli to
$(1-3\sigma)^{m+1}$ and using $(1-3\sigma)(1+3\sigma)\le1$.

For derivative words charge $V^*=(w_0,w_1/\theta,\ldots,w_m/\theta)$.
With $\rho=(w_0,w_1,\ldots,w_m)$ we have $V\le V^*\le2\rho$ entrywise.
This larger cost reduces the set of words for which vanishing is needed.
The derivative budget per unit degree becomes $e=\sigma/(2(1+\sigma))$,
independent of $w_0/v_0$. For the two normal-space comparisons set
\[
 P_n(s)=2\big[(n+2)(1+(n+2)/s)\big]^{n+2},\qquad
 M=P_m(\sigma)+3\cdot2^{m+3}P_{m+1}(e).
\]
Both $\sigma^{-1}$ and $e^{-1}$ are at most $T^7$. Thus
$M\le2^{m+6}T^{16(m+3)}$ and
\[
 M2^{m+1}w_0\le2^{3m+7+16k(m+3)}<D.
\]
By \eqref{sep}, $M2^{m+1}\rho_j<\rho_i$ whenever $0\le j<i\le m$.
The dimension here counts one elliptic direction.

\begin{lemma}[Frame exchange]\label{frame}
Let two families of $n=m+1$ vectors over a field in the same vector space
agree off index zero. Let $M,R\ge1$, $\rho_i>0$, $0<c_i\le R\rho_i$
and $MR^n\rho_j<\rho_i$ for $j<i$. For every pair of basis index sets
$A,B$ for the first and second families respectively suppose
\[
 \prod_{i\in A}\rho_i\le M\prod_{i\in B}c_i.
\]
There is no such pair with $i\in A\setminus B$ and identical membership
above $i$.
\end{lemma}
\begin{proof}
Equal cardinalities force $i>0$. In the second family, $i$ together with
the elements of $B$ above $i$ is independent by agreement with the first.
Extend within $B\cup\{i\}$ to a basis $C$, replacing some $j<i$ by $i$.
Then $\prod_C\rho>MR^n\prod_B\rho\ge M\prod_B c$.
Remove zero from $C$ if present and complete in the first family.
The product cannot decrease since zero has least weight. This contradicts
the assumed comparison with $B$.
\end{proof}

\subsection{From excess contact to a constant projection}
\begin{proof}[Proof of Theorem~\ref{minor}]
We explain how the curve argument of \cite[\S3.2]{cubic} works with
these gaps. For a curve meeting the affine chart, use its generating
coordinates on the cubic times affine $m$-space. The required inequality
bounds $1+\sigma$ times the sum of weighted contacts at the centres by
the weighted degree with source weights $(2w_0,3w_0,w_1,\ldots,w_m)$.

\clearpage
Suppose there is strict excess. The first volume test supplies an
auxiliary polynomial of sufficiently large weighted degree bound $U$,
nonzero modulo the cubic, with jets vanishing below $(1+3\sigma)U$
in the original weights. Take $U\ge6w_0$ large enough also for the
rectangular estimates of \cite{cubic} with costs $V^*$. The local
order estimate for a word subtracts its cost from the vanishing
threshold before multiplying by the contact. Replacing the cost by
the larger one preserves this lower bound. The curve vanishing argument
therefore kills all frame words of charged cost at most $eU$ on the curve.

In steps of $eU/(m+3)$ the derivative ideals have a persistent prime
component contained in the curve kernel, by the height argument of
\cite{cubic}. A centre exists by strict excess. The Jacobian $3X^2-1$
takes value $-1$ there, so it survives at this prime. Comparing the two
local length estimates at that same prime gives the basis product
inequality of Lemma~\ref{frame} for the coordinate and frame normals,
with costs $V^*$ and $R=2$. They agree off index zero. The resulting
exclusion of a highest differing index is precisely the hypothesis of
the constant-projection argument in \cite{cubic}. Both elliptic coordinates
are constant and hence zero by evaluation at the centre.

On this fibre the contact sum and degree identify with those of the
ordinary problem at $(1,U_1,\ldots,U_m)$. The second volume test
supplies the ordinary auxiliary polynomial. Use the ordinary persistence
comparison with $P_m(\sigma)$ and the last $m$ directions. The exchange
argument now uses identical frames. It forces a constant coordinate,
which rules out excess by coordinatewise distinctness of the centres
and $(1+\sigma)\theta<1$. This proves the required curve inequality.

The hyperplane and exceptional degree formulas of \cite{cubic} convert
this inequality into a uniform positive margin on noncontracted curves
meeting the chart. The contracted and outside-chart cases are unchanged.
Numerical ampleness on the blowup and the jet surjectivity theorem of
the frozen distribution give a modulus $R_0>0$ fixed before the centres.
For each coordinatewise distinct set of centres there is an $H_0$ such
that every $H\ge H_0$ divisible by $R_0$ gives a surjective packet map.
The coefficient comparison gives full row rank in \eqref{entry} with
$S=\lceil H/v_0\rceil$. Choose such a multiple at least $\max(1,L)$
and select independent columns. This proves the assertion.
\end{proof}

\section{Two bounds on the same determinant}\label{det}
\subsection{The fixed costs}
Put $\nu=1+\eps$, $x=A(1-\eta)$ and $X_*=(8m+16)T^2+1$.
The scalar exponent parameter is $\nu+1$, including the contribution of
dyadic divisibility. The approximation exponent remains $\nu$. Expansion gives
\[
 G=(\nu+1)(x-\theta)-(1-\theta)>4\eta,\qquad
 X_*<T^7<D<w_i .
\]
Write $c_{\rm lcm}$ for the least-common-multiple constant of \cite{cubic},
bounded by $6$ in \cite{ell}. The costs including dyadic clearing are
\begin{align*}
 E_a&=\frac{c_{\rm lcm}m}{\theta v_0}
       +c_{\rm lcm}\sum_i\frac1{w_i}+\frac{\theta+1}{X_*},\\
 E_b&=\frac{1000K}{w_0}+\frac{\log 2}{v_0}
          +\frac{\nu+\log(256K)}{X_*}.
\end{align*}

\clearpage
The terms involving $v_0,w_0$ sum to at most $(12m+1001)/Z<\eta$.
For the remaining terms use $K\le2^m$, $\nu+1\le3$ and
$\log(256K)\le m+8$. Their sum is at most
$(6m+\theta+1+\nu+m+8)/X_*<\eta$. Thus $E_a+E_b<2\eta$.

\subsection{The collision and displacement alternatives}
\begin{proof}[Proof of Theorem~\ref{exclude}]
Fix a putative tuple. Each $p_i$ is nonzero since $\Omega\ge2$ and
$q_i^{-\nu}<1$. Write $r_H$ for the number of rows, $\mu_H$ for the
mean of $\sum_iw_i\beta_i/H$ over the rows, and
\[
 B_H=\#\{\alpha\in\N^m:\textstyle\sum_iw_i\alpha_i\le AH\},
 \qquad c_H=\frac{\log 2}{4}\frac{\eta^2 r_H}{H B_H}.
\]
The row cutoff gives $\mu_H\le\theta$. The simplex counts of
\cite{cubic} give
\[
 c_H\longrightarrow
 \frac{\log 2}{4}\frac{\eta^2 K\theta^m}{(m+1)v_0 A^m}
 =\frac{\log 2}{4}\frac{\eta^2(B/A)^m}{4(m+1)}>3.
\]
Indeed $(B/A)^m\ge Z$ and $\eta^2 Z>10000(m+1)$.
For a nonzero selected determinant put $Y_H=\log|\Delta|/(r_HH)$.

The base-two clearing estimate of \cite{ell} gives, for all sufficiently
large $H$, every truncation and every nonzero minor,
\begin{equation}\label{low}
 -1+x-E_a\le Y_H .
\end{equation}
To see the source of $x$, expand the cleared rows in Gaussian integer
vectors. A repeated vector label kills a determinant term. The condition
for the count of low-cost labels in \cite{ell} is
\[
 (m+1)\frac{v_0}{w_0}(A/\theta)^m
 =4(m+1)KA^m\le4(m+1)/Z<\eta.
\]
Thus the low-cost fraction is eventually at most $\eta$, leaving the
factor $A(1-\eta)$. The cofactor in $q_i=1\cdot 2^{n_i}$ is one, so
the whole base divisibility contribution survives. The extra $1/X_*$
is included in $E_a$.

For $H>0$ integral and $Sv_0\ge H$, the analytic estimate of \cite{ell}
uses the growth bound for the cleared monomials, with cost $1000$.
For the same selection it gives
\begin{equation}\label{up}
 Y_H\le E_b+e_H+\max\{-c_H,-\nu(x-\mu_H)\},\qquad e_H\longrightarrow0.
\end{equation}
Choose a common cutoff for \eqref{low}, $e_H<\eta$ and $c_H>2$.
Only now apply Theorem~\ref{minor} above its ceiling. If the first
alternative attains the maximum, \eqref{low}--\eqref{up} force
$1+x<E_a+E_b+e_H<3\eta$, impossible since $x\ge0$ and $4\eta\le1$.
In the second case they force
\[
 4\eta<G=x-1+\nu(x-\theta)\le x-1+\nu(x-\mu_H)
 \le E_a+E_b+e_H<3\eta .
\]
Both alternatives are impossible.
\end{proof}
The cutoff was chosen after the tuple. This proof gives no effective
bound for the last exceptional denominator of an individual approximation.

\clearpage
\section{Methodology, Tooling, and Verification}
Mick Darling directed the research. The manuscript prose is primarily
AI-generated, and no line-by-line human verification is claimed.
DollhouseMCP's Jarvis ensemble (\lean{jarvis-ensemble}), running on Google Antigravity (\lean{Gemini Neon}), coordinated the work. OpenAI Codex
(\lean{gpt-6.3-astra}) helped develop the proof and draft the paper.
Anthropic Claude (Fable) independently reviewed the Milestone~3 sources,
including endpoints and constants. OpenAI Dot (Puck) checked the hosted
replay records for the pull request and merged proof.

The drafting environment used Codex CLI \lean{0.179.0-alpha.5.1} and
DollhouseMCP \lean{2.1.3}. Its
\href{https://dollhouseresearch.com/research/mathematical-tooling/}{portable modular ensembles} supported four checks.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\lean{diophantine-transcendence-referee} & Diophantine arguments\\
\lean{lean4-formalization-auditor} & Formalization review\\
\lean{lean4-statement-and-axiom-audit} & Statements and dependencies\\
\lean{research-claims-fact-checker} & Literature and attribution
\end{tabular}
\end{center}

\noindent
Lean sources: \url{https://github.com/DollhouseMCP/omega-base2-digits-lean}\\
Proof commit: \lean{e4fb9b2f0f17033fc0701c3a1e32d17ac6656ed2}\\
Unmodified upstream Mathlib: \lean{d13f23b723b8a846827a245b89c10fc7d3f11612}

Lean~4.34.1 reports exactly \lean{[propext, Classical.choice, Quot.sound]}
for all 60 public theorems. Both hosted checks exported the same closure.
Nanoda independently replayed all 123,416 declarations without errors.
The kernels check formal proofs. Prose, attribution and historical comparisons
remain matters for review.

\subsection*{Lean-to-paper cross-reference table}
All paths start with \lean{OmegaBase2/}. The default namespace is
\lean{QuadraticPi.OmegaBase2.Schedule}. For the curve and packet rows omit
\lean{Schedule}. For Lemma~\ref{frame} use \lean{PiExchange}.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Result & Declaration & File\\
\midrule
Theorem~\ref{main} & \lean{omega_binary_digitChanges_lower} & \lean{DigitChanges.lean}\\
Corollary~\ref{limit} & \lean{omega_binary_digitChanges_eventually} & \lean{DigitChanges.lean}\\
 & \lean{omega_binary_digitChanges_superLog} & \lean{DigitChanges.lean}\\
Theorem~\ref{exclude} & \lean{ratio_tuple_exclusion} & \lean{RatioTupleExclusion.lean}\\
Corollary~\ref{epsilon} & \lean{ratio_tuple_exclusion_of_epsilon} & \lean{RatioTupleExclusion.lean}\\
Lemma~\ref{run} & \lean{run_error} & \lean{DigitChanges.lean}\\
Lemma~\ref{approx} & \lean{marked_approximation} & \lean{DigitChanges.lean}\\
Lemma~\ref{spacing} & \lean{selectedBlock_spacing} & \lean{DigitChanges.lean}\\
Lemma~\ref{marks} & \lean{marked_card_le} & \lean{DigitChanges.lean}\\
Theorem~\ref{finite} & \lean{digitChanges_lower_finite} & \lean{DigitChanges.lean}\\
Lemma~\ref{scale} & \lean{digitScale_bounds} & \lean{DigitChanges.lean}\\
Theorem~\ref{minor} & \lean{cofinal_minors} & \lean{RatioMinors.lean}\\
Lemma~\ref{frame} & \lean{frameExchange} & \lean{ExchangeLemma.lean}\\
\midrule
Weight gaps & \lean{gaps} & \lean{RatioParameters.lean}\\
Curve bound & \lean{weighted_curve_inequality} & \lean{RatioCurveInequality.lean}\\
Packets & \lean{actual_eventual_packetMap_of_ample} & \lean{RatioInterpolation.lean}\\
Fixed costs & \lean{finite_cost_lt_two_eta} & \lean{RatioMinors.lean}\\
Bound \eqref{low} & \lean{eventually_dyadic_minor_lower} & \lean{RatioTupleExclusion.lean}\\
\bottomrule
\end{tabular*}
\end{center}
\noindent
The examples at $3/8$, the sorted ranks and the boundary
$J=2^{72}$ (where $k=8$ and $m\ell=703687441933926400$)
are checked in \lean{Controls.lean} at the repository root.

\clearpage
\raggedright
\bibliographystyle{plain}
\bibliography{references}
\end{document}